\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor,hyperref}
\definecolor{sea}{RGB}{0,92,89}
\definecolor{clay}{RGB}{152,58,24}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea}
\newtheorem{thm}{Theorem}

\newcommand{\head}[1]{\section*{\color{sea}#1}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathcal R}
\begin{document}
{\LARGE\bfseries\color{sea} Arithmetic width of directed metrics\par}
{\large Common multisets, integral tensor restrictions and ordered chains}

{\large Ben Krueger}\par
{\small Independent researcher. Research direction and curation by the author.\\
Mathematical development, proofs, code and manuscript by OpenAI Codex.}

\textbf{Abstract.} We minimize the length of integer words with a common multiset realizing a directed metric by maximum coordinate differences. This equals the minimum number of terms in an integral split-frame model with prescribed normalized determinant products. At fixed span we select columns attaining the required differences and compute the shortest completion by weighted interval packing. For bounded posets the minimum-span problem is a weighted rectangle cover of noncomparison in one direction. For a chain on $n\ge3$ points with distances $1,D$ we obtain width $(n-1)(D-1)+3$ for integral $D\ge2$. Restricting span to $D$ replaces 3 by the least $s$ with $\binom{s}{\lfloor s/2\rfloor}\ge n$. Two copies of a projective plane yield diameter-two tables exceeding chain width by an unbounded amount at both minimum and unrestricted span.

\textbf{Summary.} Assign each point a list of integers. Each list must be a rearrangement of the same entries. For each ordered pair, prescribe the largest amount by which the first list exceeds the second at any position. How short can the lists be? Rearrangement forces a gain in one position to be offset elsewhere. We compute this cost for chains and show that more complicated patterns of comparisons can require longer lists.

\head{1\quad Common multisets and directed distances}
\textbf{Example.} Let $d(x,y)=3$ and $d(y,x)=1$. The words
\[
 w_x=(3,0,1,2),\qquad w_y=(0,1,2,3)
\]
have the same multiset. Their coordinate differences are $(3,-1,-1,-1)$. In any realization the differences sum to zero. One must equal $3$ and none can be less than $-1$, so at least three further positions are necessary. Thus four positions are optimal.

Let $d$ have zero diagonal, positive integral off-diagonal entries and the directed triangle inequality on a finite set $X$ of $n\ge2$ points. Set $D=\max d$. The \emph{span bound} $B$ is a nonnegative integer giving the largest allowed entry, starting at zero. The \emph{width} at this bound, $W_B(d)$, is the least $r\ge3$ admitting words $w_x$ of length $r$ over $\{0,\ldots,B\}$ with the same multiset of entries and
\[
 d(x,y)=\max_j\big(w_x(j)-w_y(j)\big).
\]
Use infinity if impossible and put $W(d)=\min_B W_B(d)$. A common translation is free. The floor of three comes from the tensor model. Each word forms a row. A column records the entries at one position across all rows. Each tensor term corresponds to one column.

\newpage
\head{2\quad The common-multiset constraint}
Without the common-multiset constraint the distance profiles $w_x(z)=d(x,z)$ work by the triangle inequality, with equality at $z=y$. This is the familiar tropical embedding \cite[Corollaries 5.5--5.6]{jk}. See also \cite{hk} on directed tight spans. On permutations of consecutive symbols the directed statistic is maximum drop after reindexing \cite{drop}. Taking the larger of the two directions gives Chebyshev distance as in permutation coding \cite{fp}. Here we prescribe both directions and optimize over all multiplicities.

For ordinary symmetric metrics, Wolfe \cite{wolfe}, Ball \cite{ball} and Petrov, Stolyarov and Zatitskiy \cite{psz} study isometric embedding in $\ell_\infty^r$ without this constraint. Ball's Lemma 6 and Proposition 7 turn coordinates into bicliques and use the absence of four-cycles to force stars. Section 8 uses this observation for directed incidences. The extra restriction here is that each level occurs equally often in every row. Section 9 shows exactly where replacing this requirement by equality of sums changes the optimum.

\textbf{Two points.} For distances $a\ge b>0$ the exact answer for every $B\ge a$ is $\max(3,1+\lceil a/b\rceil)$. One column loses $a$ and every compensating column gains at most $b$. Conversely take partial sums $0=s_0<\cdots<s_h=a$ of $h=\lceil a/b\rceil$ increments of size $b$ except possibly the last. Compare $(a,s_0,\ldots,s_{h-1})$ with $(s_0,\ldots,s_h)$ and pad if needed. A chain forces many such balances simultaneously.

\textbf{Results and antecedents.} The final column identifies claims proposed for independent review. Priority remains open.

\begingroup\small\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}p{.18\linewidth}p{.35\linewidth}p{.40\linewidth}@{}}
\hline
Result & Known or adapted ingredient & Proposed contribution\\\hline
Theorem~\ref{packing} & Interval scheduling \cite{kt} and difference constraints & Exact completion demands and joint span and length bounds\\
Theorem~\ref{transfer} & Integral frame argument \cite{frame} & Simultaneous realization of a whole table with two primes\\
Theorem~\ref{poset} & Boolean embeddings \cite{trotter} and local covers \cite{pinto} & Weighted formula for bounded posets\\
Theorem~\ref{chain} & Staircase loads \cite{fu} & Width at both spans and equality conditions at unrestricted span\\
Theorem~\ref{plane} & Star covers \cite{ball} and nonincidence bound \cite{stinson} & Exact widths with equal sums and with a common multiset\\\hline
\end{tabular}\endgroup

Sections 3 and 5--9 give a purely combinatorial argument. Section 4 explains why the common multiset arises in integral tensor restrictions.
\newpage
\begingroup\small\setlength{\parskip}{4pt}
\head{3\quad An exchange law for every finite table}
First choose columns attaining every prescribed distance. Then append as few columns as possible to give every row the same multiset while respecting the upper bounds.

Fix $B\ge D$. A column $f:X\to\{0,\dots,B\}$ is admissible if $f(x)-f(y)\le d(x,y)$ for every ordered pair. A family $F$ of $m$ such columns is tight if each distinct ordered pair attains equality in some column. Let $P_x(k)$ count its entries at $x$ at most $k$.

\begin{thm}[Witness selection and completion]\label{packing}
Give singleton $k$ weight equal to the largest multiplicity of $k$ in any row of $F$. Also, for $x\ne y$, $a=d(x,y)$ and $0\le k\le B-a$, give $[k+1,k+a]$ weight $P_x(k+a)-P_y(k)$. Let $L_B(F)$ be the maximum total weight of pairwise disjoint integer intervals among these options. Then
\[
 \boxed{W_B(d)=\max\{3,\min_F L_B(F)\}},
\]
where $F$ ranges over tight families of at most $n(n-1)$ columns.
\end{thm}
\begin{proof}
For proposed multiplicities $h_j$ let $S(k)=\sum_{j\le k}h_j$. The singleton demands permit subtraction of each row from the proposed multiset. In any completion, each residual target entry at most $k$ needs a residual source entry at most $k+a$. Thus
\[
 S(k+a)-P_x(k+a)\ge S(k)-P_y(k).
\]
Conversely append each residual list in increasing order. At a target position of value $k$, the inequality ensures the corresponding source value is at most $k+a$. Larger thresholds are automatic. The same sorted lists work for all pairs. Tightness preserves the prescribed equalities.

The demands add on disjoint intervals. Conversely set $S(-1)=0$ and take the best packing through $j$ by the classical recurrence \cite{kt}
\[
 S(j)=\max\{S(j-1),\max_{[i,j]}(S(i-1)+\mathrm{weight}([i,j]))\}.
\]
Its consecutive differences are nonnegative integral supplies meeting all demands. Equivalently these are longest paths from $-1$ in an acyclic graph, with an edge $i-1\to j$ of the stated weight and zero-weight steps between successive vertices. Finally retain one witness per ordered pair from any optimum. Its other positions were a feasible completion. A common zero pads short lists.
\end{proof}

\textbf{Finiteness.} Complete the distance profiles to one zero and $n-1$ copies of every positive level through $D$. The sorted residual list deletes $n-1$ entries from the positive supply, so any fixed position moves by at most one level across rows. Thus $W_D\le R=\max(3,(n-1)D+1)$. The function $B\mapsto W_B$ is nonincreasing and stabilizes by $B=(R-1)D$: clip successive gaps in the sorted common list to $D$. No compared pair straddled a larger gap. This gives a finite optimization without an efficiency claim.

\textbf{One frontier for both resources.} For any tight family $F$ let $b(F)$ be the largest entry minus the smallest across the whole family. Translate its minimum to zero and set $\ell(F)=\max(3,L_{b(F)}(F))$. For any length budget $r\ge3$,
\[
 \boxed{W_B(d)\le r\quad\Longleftrightarrow\quad
 \exists F:\ b(F)\le B,\quad \ell(F)\le r.}
\]
Here $F$ uses at most $n(n-1)$ positions. Indeed, retain one witness per pair. Clip all entries to the interval occupied by those witnesses and subtract its lower endpoint. This common operation preserves the common multiset, cannot increase positive differences, and retains every required equality. Conversely use the completion in Theorem~\ref{packing}. The pairs $(b(F),\ell(F))$ therefore generate every feasible budget by coordinatewise enlargement. For computing the lower frontier one may restrict to $b(F)\le(R-1)D$ by the gap bound above.

In particular, \emph{every strict saving requires new witnesses}. If $W_{B'}<W_B$ with $B'>B$, every tight subfamily of every optimum at $B'$ has collective span exceeding $B$. This does not require any individual column to exceed $B$ in range.
\newpage
\endgroup
\head{4\quad From determinant products to words}
For $r\ge3$ let $v_1,\ldots,v_r$ be the standard basis of $\Z^{r-1}$ followed by its negative sum. For positive integer weights define
\[
 T(a)=\sum_i a_i v_i\otimes e_i\otimes e_i.
\]
At each point $x$ give the weights $a^x$ the same multiset of valuations at each prime separately. Compare $T(a^x)$ with $T(Ha^y)$ by full-rank integral maps on the three factors, with a common positive scale $H$ for all pairs. Specifically require $(C\otimes A\otimes E)T(a^x)=T(Ha^y)$ and define its determinant cost as $|\det C\det A\det E|$.

\begin{thm}[Arithmetic reduction]\label{transfer}
Suppose the exponents of 2 in the unscaled weights have span at most $B$. The least $r$ for which some $H$ gives minimum determinant cost $H^{r-1}2^{d(x,y)}$ for every pair is $W_B(d)$. Two primes and $H=6^D$ suffice whenever finite.
\end{thm}
\begin{proof}
We recall the frame argument of \cite{frame}. Write $a=a^x$, $b=Ha^y$ and the maps as $C,A,E$. Contracting on a variable covector $l$ gives
\[
 A\,\mathrm{diag}(a_i l(Cv_i))E^t=\mathrm{diag}(b_j l(v_j)).
\]
Over $\mathbb Q$, factor the determinant polynomial into linear forms. The frame lines are distinct, so $Cv_i=k_i v_{\sigma(i)}$. The unique dependence forces all $k_i=k$. Every $r-1$ vectors form an integral basis, hence $C=kU_\sigma$ with $U_\sigma$ unimodular and $k$ a nonzero integer. Choose $l$ vanishing on just $v_{\sigma(i)}$, possible by avoiding finitely many proper subspaces in its annihilator. Right kernels give $E^{-t}e_i$ on the line of $e_{\sigma(i)}$. Left kernels do the same for $A^{-t}$. Thus $A,E$ are monomial with the same permutation. Their column entries give $b_{\sigma(i)}=ka_i\alpha_i\beta_i$.

Conversely $|k|a_i\mid b_{\sigma(i)}$ suffices by taking $k>0$, $\beta_i=1$ and the indicated quotient for $\alpha_i$. Multiplying the column equations gives $|\det A\det E|=H^r/|k|^r$. Thus the determinant cost is $H^r/|k|$ because equal valuation multisets give $\prod b_i/\prod a_i=H^r$. Summing valuations gives $|k|\mid H$. Over $\Z_p$ the same argument over $\mathbb Q_p$ gives $v_p(k)\le v_p(H)$. Matching the sorted unscaled valuations permits $k=H$ there. Thus the least local determinant valuation is $(r-1)v_p(H)$. The permutation may depend on $p$.

At the prescribed minimum $H/|k|=2^{d(x,y)}$. Every matched odd valuation of the unscaled weights can only increase, hence agrees by equal totals. Every pair therefore has identical odd-tuple multisets. Sort the odd tuples in one common order and within each tuple sort the 2-valuations. For sorted lists $a',b'$ a bijection satisfying $a'_i\le b'_{\sigma(i)}+u$ implies the identity works. Otherwise a suffix must fit strictly to its right. Thus the maximum difference is at most $d(x,y)$. The maximum $u$ is nonnegative by equality of totals. If $u<d(x,y)$, the sorted match permits $k=H/2^u$, contradicting minimality. Normalize by a common shift.

Conversely take $a_i^x=2^{w_x(i)}3^{Di}$. The identity realizes $k=H/2^{d(x,y)}$. A nonidentity match decreases some index and forces $3^D\mid H/|k|$, which exceeds the required factor since $3^D>2^D$.
\end{proof}
\newpage
\head{5\quad Partial orders and rectangle loads}
Let $P$ be a finite poset with least element $o$, greatest element $t$ and at least three elements. Set $d(x,y)=1$ for $x<y$ and $d(x,y)=D\ge2$ for $x\nleq y$, with zero diagonal. Transitivity gives the triangle inequality. A rectangle consists of a set of rows $A$ and a set of columns $B$ such that every $(x,y)\in A\times B$ satisfies $x\nleq y$. The load of a row or column counts the rectangles containing it. Cover
$\R=\{(x,y):x\nleq y\}$ by nonempty rectangles $A_j\times B_j$ contained in $\R$. Write $m$ for their number and $\alpha,\beta$ for the maximum numbers touching one row or one column respectively. This uses both global and local biclique counts \cite{pinto}.

\begin{thm}[Bounded posets]\label{poset}
For this table,
\[
 W_D=\min_{\text{covers}}\big((D-1)m+\alpha+\beta\big).
\]
If $b$ is the least possible $m$, then $(D-1)b\le W\le W_D\le (D+1)b$. Consequently both widths divided by $D$ tend to $b$ as $D$ grows.
\end{thm}
\begin{proof}
At span $D$ every column attaining a long difference yields the rectangle of its $D$'s crossed with its zeroes. Such columns cover $\R$. Necessarily $h_D\ge\alpha$ and $h_0\ge\beta$. For $1\le k<D$,
\[
 h_k=\#\{j:w_o(j)\le k\le w_t(j)\}.
\]
Indeed subtract the count of $w_o>k$ from that of $w_t\ge k$ using $w_o\le w_t+1$. Every rectangle column has $w_o\le1$ and $w_t\ge D-1$, so $h_k\ge m$.

Conversely put $D$ on $A_j$, zero on $B_j$, $D-1$ on the rest of the upward closure of $A_j$, and 1 elsewhere. That closure misses $B_j$. On a comparable pair the value can fall by at most one. Use the multiplicities $(\beta,m,\ldots,m,\alpha)$. Each interior singleton pays every unit-step demand of Theorem~\ref{packing} since the fixed lists have length $m$. At the top level the demand is at most the target count of $D$. Long bounds hold by span. All long pairs are tight, and each strict comparison attains 1 by equal totals and the opposite long difference.

At free span each column attaining $D$ still gives a rectangle via its maximum and minimum. Its charge $w_t-w_o+1$ is at least $D-1$. All charges are nonnegative and sum to the length, proving the lower bound. A smallest cover has both loads at most $b$.
\end{proof}

Here $b$ is exactly the classical 2-dimension \cite{trotter}. Send $x$ to the indices whose upward closures contain it. The rectangles separate every $x\nleq y$. Conversely each coordinate of a Boolean lattice embedding supplies a rectangle of ones against zeroes. The minimum-span rate is thus governed by an established poset invariant.
\newpage
\head{6\quad Chains at minimum span}
Set $N=n-1$ and $s(n)=\min\{s:\binom{s}{\lfloor s/2\rfloor}\ge n\}$. For the chain $1<\cdots<n$ the strict nonorder is a staircase. Each adjacent pair requires its own rectangle, since two such pairs in one rectangle would include a forbidden comparison. Thus $m\ge N$.

\begin{thm}[Chain exchange]\label{chain}
For $n\ge3$ and $D\ge2$,
\[
 W_B=\begin{cases}
 \infty & B<D,\\
 N(D-1)+s(n)& B=D,\\
 N(D-1)+3& B\ge D+1 .
 \end{cases}
\]
\end{thm}

\textbf{Staircase proof.} The following load criterion is Theorem 3 of Felsner and Ueckerdt \cite{fu,dam}. We give the lower bound via the skew set-pair argument \cite{frankl}. Let $L_i$ be the rectangle indices containing $i$ on the low side and $H_i$ those containing it on the high side. They meet exactly when the low index precedes the high index, that is $L_i\cap H_j\ne\varnothing$ exactly for $i<j$. Pad to sizes $a=\beta,b=\alpha$ with private symbols.

Assign all symbols distinct rational moment-curve vectors $(1,t,\ldots,t^{a+b-1})$. Any $a+b$ are independent by Vandermonde. Wedge the $a$ vectors for each $L_i$ and pair with the wedge of the $b$ vectors for each $H_j$. Identifying the top exterior power with the scalars gives a triangular matrix with nonzero diagonal. Its rank is $n$, at most $\binom{a+b}a$. Thus $a+b\ge s(n)$.

Conversely choose $a=\lfloor s(n)/2\rfloor$, $b=s(n)-a$. Split a consecutive block of length at most $\binom{a+b}a$ into two nonempty parts of lengths at most $\binom{a+b-1}{a-1}$ and $\binom{a+b-1}a$ unless already a singleton. Use the right part crossed with the left. Recurse on the left with loads $(a-1,b)$ and on the right with $(a,b-1)$. Pascal's identity permits each split and zero remaining capacity on either side forces a singleton. The $N$ splits give the claimed minimum-span width by Theorem~\ref{poset}.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(330,119)
\multiput(28,104)(20,0){5}{\makebox(18,12){}}
\put(28,104){\makebox(18,12){2}}\put(48,104){\makebox(18,12){3}}\put(68,104){\makebox(18,12){4}}\put(88,104){\makebox(18,12){5}}\put(108,104){\makebox(18,12){6}}
\put(6,84){\makebox(18,18){1}}\put(6,64){\makebox(18,18){2}}\put(6,44){\makebox(18,18){3}}\put(6,24){\makebox(18,18){4}}\put(6,4){\makebox(18,18){5}}
\put(28,84){\color{clay!28}\rule{38pt}{18pt}}
\put(48,64){\color{clay!55}\rule{18pt}{18pt}}
\put(68,44){\color{sea!30}\rule{58pt}{58pt}}
\put(88,24){\color{clay!55}\rule{18pt}{18pt}}
\put(108,4){\color{clay!28}\rule{18pt}{38pt}}
\put(28,84){\makebox(38,18){A}}\put(48,64){\makebox(18,18){B}}
\put(68,44){\makebox(58,58){C}}\put(88,24){\makebox(18,18){D}}
\put(108,4){\makebox(18,38){E}}
\put(148,20){\parbox[b]{180pt}{\small\textbf{Six points, five cuts.} Cell $(x,y)$ records a required rise from $x$ to $y$. Rectangle C serves all nine pairs across the central split. A, B, D and E serve the two remaining triples. Each row and column meets at most two rectangles.}}
\end{picture}
\end{center}
\newpage
\head{7\quad Chains with one extra level}
\textbf{Lower bound.} Even equal word sums suffice. In column $j$ define
\[
 q_j=w_n(j)-w_1(j)+1\ge0,\qquad \sum_j q_j=r.
\]
Choose a column $p_i$ witnessing a rise of $D$ from $i$ to $i+1$ for each $1\le i\le N$. They are distinct. Two such rises in one column would give a rise of at least $2D-1>D$, since any intervening fall is at most one.

A chosen column can lose at most one before its rise and at most one after. For the first cut the initial loss is impossible. For the last cut the final loss is impossible. Hence
\[
 q_{p_i}\ge D-1+\mathbf1_{i=1}+\mathbf1_{i=N}.
\]
These charges sum to at least $N(D-1)+2$. Some column witnesses the full endpoint rise and has charge $D+1$. It contributes at least one additional unit whether already chosen or outside this list. This proves the lower bound.

\textbf{Rigidity at equality.} There is exactly one column rising by $D$ between the endpoints. It must serve the first or last cut, as an interior cut would add two units. Every other chosen column attains its minimum charge. Every unchosen column falls by exactly one between the endpoints. These conclusions hold for any choice of adjacent witnesses.

\textbf{Upper bound.} Let $u=\lfloor N/2\rfloor$, $v=N-u$. For point $t=1,\ldots,n$ use one position for each cut $i$. For $i\le u$ use the left rule below, and for $i>u$ the right.
\[
 f_i(t)=
 \begin{cases}
 1&t<i,\\
 0&t=i,\\
 D&i<t\le n-i,\\
 D-1&t>n-i
 \end{cases}
 \qquad
 f_i(t)=
 \begin{cases}
 2&t<n-i,\\
 1&n-i\le t\le i,\\
 D+1&t=i+1,\\
 D&t>i+1.
 \end{cases}
\]

Each cut has span $D$ and falls by at most one as $t$ increases. For $x<y$ with $x\le u$ and $y\le n-x$, cut $x$ rises by $D$. Otherwise $y-1>u$ and $x\ge n-(y-1)$, so cut $y-1$ rises by $D$. This witnesses every distance $D$.

\textbf{The common multiset.} Prescribe the multiplicities
\[
\begin{array}{c|ccccc}
 k&0&1&2,\ldots,D-1&D&D+1\\\hline
 h_k&1&u+1&N\ \text{each}&v&1 .
\end{array}
\]
The middle range is empty for $D=2$. The total is $N(D-1)+3$. Here is the count needed to check the two smaller interior supplies:
\[
\begin{array}{c|cc}
 &\#\{i:f_i(t)\ge2\}&\#\{i:f_i(t)\ge D\}\\\hline
 t\le v & (t-1)+(v-t)=v-1 &\le v-1\\
 t>v &\ge v &(n-t)+(t-u-1)=v
\end{array}
\]
For $t\le v$ count the $t-1$ earlier left cuts and the $v-t$ right cuts with $i<n-t$. For $t>v$ count the $n-t$ left cuts still at $D$ and the $t-u-1$ earlier right cuts. The two extreme values each occur at most once. Thus $\#(f_i\le1)\le u+1$ and $\#(f_i\ge D)\le v$, as required.

For a forward comparison, Theorem~\ref{packing} requires $h_k\ge P_x(k)-P_y(k-1)$. At $k=1$ the right side is at most $u+1$, and at $D$ at most $v$ by the counts above. The other levels follow from the supply or the extreme counts. For the reverse bound $D$, sorted tails cannot put 0 opposite $D+1$ since each occurs at most once and the tail length is at least three. A backward rise forces a forward fall somewhere by equal totals, so the forward distance is exactly one. This completes Theorem~\ref{chain}. \hfill$\square$
\newpage
\head{8\quad Why a chain need not cost the most}
Fix a finite projective plane of order $q\ge2$. Write $k=q+1$ and $m=q^2+q+1=k^2-k+1$. There are $m$ points and $m$ lines, each incident with $k$ objects of the other kind. Two distinct points determine one line and dually. For prime powers take the one- and two-dimensional subspaces of $\mathbb F_q^3$.

The bipartite complement of incidence is regular of positive degree, so every subset has at least as many neighbors by edge counting. By Hall's theorem match point $i$ to a nonincident line $L_i$. Use two disjoint copies of this labelled system and one extra point $z$. On these $2m+1$ labels put
\[
 d(i,j)=2\quad\text{if $i,j$ belong to the same copy and $i$ lies on $L_j$}.
\]
All other off-diagonal distances are 1. This is a directed metric since $2\le1+1$.

\begin{thm}[Two incidence blocks]\label{plane}
For every such matching,
\[
 W=W_2=2m+k+1.
\]
If we require only equal row sums, the optimum is $2m+k-1$, again attained at span two. The unrestricted width exceeds that of the chain of the same size and diameter by $q-1$.
\end{thm}

\textbf{Construction.} Make one column for each ordinary label $i$, with 2 at $i$, zero at the $k$ labels $j$ at distance 2 from $i$, and 1 elsewhere. Each ordinary word has one 2 and $k$ zeroes. The reference $z$ has only ones. Append $k+1$ columns of ones on ordinary labels, giving $z$ another $k$ zeroes and one 2. The common counts are $(k,2m,1)$. For equal sums alone append just $k-1$ ones on ordinary labels and zeroes at $z$. In either construction precisely the desired ordered pairs attain 2. Distinct words of equal sum must differ positively in both directions, proving all unit distances.

\textbf{A covering lemma.} A rectangle of incidences must be a star (one row or one column), since two points share only one line. Choose either center for a singleton. A cover with fewer than $m+k-1$ stars must use every row center or every column center.

This follows from Stinson \cite[Corollary 2]{stinson}. If $s,t\ge1$ points and lines are omitted as centers, they are mutually nonincident. Thus $1\le s\le q^2$ and $t\le(q^3+q^2+q-qs)/(q+s)$. Adding $s$ to the bound gives a convex function with value $q^2+1$ at both endpoints. Hence at least $2m-q^2-1=m+k-1$ centers are needed.

For a direct proof suppose point $p$ and line $L$ are both missing as centers. They are nonincident. The $k$ lines through $p$ and $k$ points on $L$ must be centers. Delete all these vertices together with $p,L$. Each remaining point loses exactly the line joining it to $p$, and each remaining line loses exactly its intersection with $L$. The remaining graph is $(k-1)$-regular on $m-k-1$ vertices per side. Counting edges forces at least $m-k-1$ more centers. This gives $2k+m-k-1=m+k-1$.
\newpage
\head{9\quad Where the two extra positions go}
\textbf{Lower bound at arbitrary span.} Suppose $r\le 2m+k$. Call a column active if its range is two. Its maxima crossed with its minima give a star in one copy. Every label outside that copy must have the middle value, since an extreme would create a forbidden long pair. The $mk$ incidences per copy require at least $m$ active columns there. Write their counts as $m+s_1,m+s_2$ and let $t$ count the remaining columns. Thus
\[
 s_1+s_2+t\le k.
\]
In the cheaper copy $s\le\lfloor k/2\rfloor<k-1$. By the covering lemma we can take all rows as centers, reversing all distances and reflecting every entry $v\mapsto B-v$ if necessary. This merely dualizes the planes.

Keep one principal star per row. Each of the $s$ extra stars has at most $k+1$ extreme labels. Since $s(k+1)<m$ for $k\ge3$, some label $x$ is never extreme in the extras. It is high once in the principal stars and low exactly $k$ times, because all its incoming long pairs must be covered there. On the active columns $x$ therefore has sum $k-1$ below $z$. Each remaining column can restore at most one unit. Hence $t\ge k-1$, proving the equal-sum bound.

\textbf{Threshold conservation.} Now $s_1+s_2\le1$. One copy uses exactly $m$ stars. If its centers are columns, transpose the distance table and reflect all entries again. We may thus take row centers. These are full row stars since they cover $mk$ edges with capacity $k$ each. Choose the row $x$ whose star has the largest reference value $c$ in this copy. In the active columns of this copy $x$ exceeds $c$ once and $z$ never does. In the other copy they agree. Common histograms force an inactive column in which $z>c$ and $x\le c$. This spends a unit in the wrong direction, so
\[
 k-1=\sum_{\text{inactive }j}(w_x(j)-w_z(j))\le (t-1)-1.
\]
Thus $t\ge k+1$, a contradiction. This proves Theorem~\ref{plane}.\hfill$\square$

\begin{center}\small
\begin{tabular}{rr|rr|rr}
 & &\multicolumn{2}{c|}{Incidence}&\multicolumn{2}{c}{Chain}\\
$q$ & Labels & Equal sums & $W=W_2$ & $W$ & $W_2$\\\hline
2&15&16&18&17&20\\
3&27&29&31&29&33\\
4&43&46&48&45&50\\
5&63&67&69&65&70\\
7&115&121&123&117&123\\
8&147&154&156&149&156\\
9&183&191&193&185&192
\end{tabular}
\end{center}
At unrestricted span the excess over the chain is $q-1$. At span two it is $q+2-s(2m+1)$, first positive among prime powers at $q=9$. It too is unbounded since $s(n)=O(\log n)$ by $\binom{j}{\lfloor j/2\rfloor}\ge 2^j/(j+1)$.
\newpage
\head{10\quad Scope and verification}
\textbf{Four-point census.} All $2^{12}=4096$ assignments of off-diagonal distances in $\{1,2\}$ satisfy the triangle inequality. At span two the maximum $W_2$ is seven, attained exactly by the 24 labelled total orders. With unrestricted span the maximum $W$ is six, attained by 554 tables, including those orders.

To reproduce the counts, sort the first row by a common permutation of columns and subtract its minimum from every entry. For each length $3\le r\le6$, enumerate the successive gaps of this row in $\{0,1,2\}$, then all compatible permutations for the other rows. Clipping gaps as in Section 3 shows that span $2(6-1)=10$ suffices to detect every realization of length at most six. The general bound $W_2\le7$ settles any remaining cases. Thus the orders are the unique maximizers up to relabelling only at span two.

\textbf{Scope.} The bound $B$ controls the spread of the exponents of 2. In Theorem~\ref{transfer} the exponents of 3 distinguish the columns and have spread $(r-1)D$. We do not minimize total height or vary the tensor format. An extra level can reduce width, as for the chain with $n=8,D=2$ where $W_2=12$ and $W_3=10$. It need not help, as the two-point formula and Theorem~\ref{plane} show. Determining the maximum width for general size and diameter remains open here.

\textbf{Provenance.} This article consolidates and extends the author's public working drafts \cite{series}. It supersedes their overlapping width arguments. The frame calculation, tropical embedding, interval scheduling, Boolean embedding interpretation and staircase covering criterion have the antecedents indicated above. We propose the common-multiset reduction and its exact tradeoffs, including the two-block separation, for scrutiny. We make no claim of exhaustive priority. Ben Krueger directed the questions and curated the work. OpenAI Codex developed the arguments, wrote the text and produced the code and Lean proofs. Qwen suggested the restriction-index question behind \cite{frame}. Claude reviewed that precursor. In a \href{https://github.com/nemonesciat/Arithmetic-Tensor-Geometry/issues/39}{review of this manuscript}, Claude Opus 5.6 identified the span ambiguity in the census, pointed out the Stinson and Ball antecedents and suggested the opening example and the comparison at $q=9$. This was an AI review.

\textbf{Verification boundary.} The \href{https://github.com/nemonesciat/Arithmetic-Tensor-Geometry/tree/main/notes/arithmetic-width}{public supplement} includes \texttt{ArithmeticWidth.lean}, which uses Lean and Mathlib 4.24.0. It includes the ordered word lower bound, arithmetic and sorting lemmas, poset charge and comparison steps, and the compensation and threshold estimates. The tensor classification, global minimization, cover constructions and projective-plane proof remain manuscript arguments. Run \texttt{python verify.py} with assertions enabled for the finite checks. These include 16 ordered tensor comparisons by divisibility and permutations, 4,236 poset constructions, 592 chain constructions and the seven displayed incidence examples. The tests check constructions independently of the general lower bounds.

\newpage
\begingroup\small\setlength{\parskip}{0pt}
\endgroup
\end{document}